\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[letterpaper,margin=1.14in]{geometry}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
  pdftitle={Weak Dimension and Ideal Multiplication in Adic Lifts of Valuation Rings},
  pdfauthor={longjia X},pdfsubject={Commutative algebra and p-adic Hodge theory}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\m}{\mathfrak m}
\newcommand{\n}{\mathfrak n}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}
\newcommand{\cO}{\mathcal O}
\newcommand{\Kc}{\widehat K}
\newcommand{\Ainf}{A_{\mathrm{inf}}}
\newcommand{\dbt}{\mathbin{\otimes^{\mathbf L}}}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\Tor}{Tor}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\fd}{fd}
\DeclareMathOperator{\wdim}{w.dim}

\title[Weak dimension and ideal multiplication]{Weak Dimension and Ideal Multiplication in Adic Lifts of Valuation Rings}
\author{longjia X}
\makeatletter
\def\@setauthors{\begingroup\trivlist\centering\item\relax
  \normalfont\large\authors\endtrivlist\endgroup}
\makeatother
\date{January 2, 2027}
\begin{document}
\begin{abstract}
Let $A$ be complete and separated for a regular parameter $\pi$,
with $A/\pi A$ a nondiscrete rank-one valuation domain.
We prove that $A$ and $A[1/\pi]$ have weak global dimension two
if the value group is $\R$ and the completed fraction field is
spherically complete, and three otherwise. In the latter case we
construct two cyclic modules whose third Tor is $A/J$, where $J$
is the intersection of the powers of the maximal ideal.
In arbitrary rank, if the value group is nonzero with no least
positive element, we prove that multiplication $J\otimes_A J\to J$
is an isomorphism and compute $\fd_A J$. For Witt vectors we answer
Kedlaya's questions on ordinary tensor multiplication and coherence
after inverting $p$. We also classify divisors of Fontaine's
cyclotomic element over several fields. Over every finite extension
of the completed cyclotomic tower the possible supports are precisely
the finite and cofinite sets.
\end{abstract}

\maketitle
\makeatletter
\def\@evenhead{\normalfont\scriptsize\rlap{\thepage}\hfil longjia X\hfil}
\makeatother
\begin{center}
\small\textbf{Generated with AI assistance. Not peer reviewed.}\\
Selected results have been formally verified in Lean. See the appendix for the precise scope.
\end{center}

\section{Introduction}\label{s:intro}

A nonfield valuation domain has weak dimension one. Lifting it across
a single regular parameter can raise this dimension by two, even in
rank one. We construct a pair of cyclic modules detecting every prime
where this occurs. The annihilator of their third Tor also governs
the tensor product question for Witt vectors.

Throughout, rings are commutative with identity. Let $\pi$ be a regular
nonunit of $A$ and suppose that
\[
 A\simeq\varprojlim_{n\ge1} A/\pi^n A,\qquad
 V=A/\pi A
\]
with $V$ a valuation domain having fraction field $K$, maximal ideal
$\m$, residue field $k$, and additive value group $\Gamma$. The displayed
isomorphism is the canonical map. We write
\[
 \n=\{a\in A:\bar a\in\m\},\quad
 J=\bigcap_{n\ge1}\n^n,\quad Q=A/J,\quad B=A[1/\pi].
\]
Bars denote reduction modulo $\pi$. Examples include $V[[T]]$ with
$\pi=T$ and, for perfect $V$ of characteristic $p$, $W(V)$ with
$\pi=p$. We require no ring section of $A\to V$.

Write $\wdim R=\sup_M\fd_R M$ over all $R$-modules $M$.
In rank one we view $\Gamma$ as a subgroup of $\R$ and write
$\Kc$ for the completion of $K$. Spherical completeness means that
every chain of nonempty closed balls has nonempty intersection.
Our criterion is invariant under rescaling.
\begin{equation}\tag{S}\label{S}
 \Gamma=\R\qquad\text{and}\qquad \Kc\text{ is spherically complete}.
\end{equation}

\begin{theorem}[Weak dimension]\label{thm:main}
Suppose that $\Gamma$ is a dense subgroup of $\R$. Then
\[
 \wdim A=\wdim B=
 \begin{cases}
  2&\text{if \eqref{S} holds},\\
  3&\text{otherwise}.
 \end{cases}
\]
Condition \eqref{S} is equivalent to coherence of either ring and to
the GCD property of either ring. In the second case there are nonzero
$X,Y,Z\in A$ with
\[
 \Tor^A_3(A/(X,Y),A/(X,Z))\simeq Q.
\]
For arbitrary modules $U,V'$ one has $J\Tor^A_3(U,V')=0$.
Consequently, when \eqref{S} fails, $J$ is the common annihilator
of all third Tor groups and
\[
 \{\mathfrak p\in\operatorname{Spec} A:
      \wdim A_{\mathfrak p}=3\}=V(J).
\]
All these assertions localize to $B$, where the displayed third Tor
is the field $\Frac Q$.
\end{theorem}

Here the common annihilator means the intersection of the annihilator
ideals. The locus in the theorem consists of two primes in $A$ and one
in $B$. For instance, take $A=W(\cO_{\C_p^\flat})$. Here
$\Gamma=\Q$, so both weak dimensions are three. The third Tor of
the displayed pair is $W(\overline{\F}_p)$ integrally and
$W(\overline{\F}_p)[1/p]$ on the generic fiber. In the power
series case one obtains $k[[T]]$ and $k((T))$, respectively,
for dense rank-one value groups when \eqref{S} fails.
The next theorem explains the appearance of these coefficient rings.

\begin{theorem}[Ideal multiplication]\label{thm:deep}
Suppose that $\Gamma$ is nonzero and has no least positive element.
Then $Q$ is a complete discrete valuation ring with uniformizer $\pi$.
Every finite family in $J$ has the form
\[
                 f_i=xu_i+yv_i,\qquad x,y,u_i,v_i\in J.
\]
Multiplication induces isomorphisms
\[
 J\otimes_A J\simeq J,\qquad J\dbt_A J\simeq J,\qquad
 Q\dbt_A Q\simeq Q .
\]
If $\Gamma_{>0}$ has a countable coinitial subset, the pair $x,y$ may
be chosen regular and $(\fd_A J,\fd_A Q)=(1,2)$. Otherwise a single
common factor suffices and the dimensions are $(0,1)$.
\end{theorem}

A subset is coinitial if some member lies at or below each given
positive value. For a nontrivially valued perfect field of characteristic
$p$, the value group is $p$-divisible, $J=W(\m)=\ker(W(V)\to W(k))$,
and Theorem~\ref{thm:deep} applies in every rank. It answers
Kedlaya's question~\cite[Remark 1.4]{Ked} affirmatively for the
ordinary tensor product. Surjectivity allows finite sums of products,
so the obstruction to a single product in \cite[Example 1.5]{Ked}
is compatible with the theorem.

\begin{corollary}[Witt vectors]\label{cor:witt}
Let $K$ be a perfect field of characteristic $p$ with a nontrivial
valuation of any rank. Either of $W(V)$ and $W(V)[1/p]$ is coherent
if and only if the ordered group is isomorphic to $\R$ and the
completion for this rank-one valuation is spherically complete.
The same criterion holds for being a GCD domain. In the positive
case all finite matrix kernels over both rings are finite free.
Otherwise there are nonzero $x,y\in W(V)$ such that $(x)\cap(y)$
is not countably generated in either ring.
\end{corollary}

This answers the localization question in Kedlaya~\cite[Remark 1.3]{Ked}.
We prove the higher-rank assertion in Section~\ref{s:high}. The formula
for weak dimension in Theorem~\ref{thm:main} concerns rank one only.
For the trivial valuation the Witt ring is a discrete valuation ring
and its localization is a field.

\subsection*{Weak dimension and prior work}
When $V[[T]]$ is coherent, J{\o}ndrup and Small~\cite[Lemma 1]{JS}
give $\wdim V[[T]]=\wdim V+1$. For $\Gamma$ a proper dense subgroup
of $\R$, Jones~\cite[Theorem A]{Jones} constructed a $V$-flat module
of flat dimension at least two over $V[[T]]$.
Aouichaoui, Jones and Wang~\cite[Theorem A]{AJW} stated the rank-one
coherence criterion and, in the noncoherent case,
$\wdim V[[T]]=\wdim V((T))>2$. We cite their second version to
record this overlap. The preprint was withdrawn in version~3.
Our proofs are independent of it.

Li's theorem on free power series rings~\cite[Theorem D]{Li},
specialized to one variable, also characterizes coherence and weak
dimension two for $V[[T]]$. For dense $\Gamma\subseteq\R$, Li's
condition is equivalent to \eqref{S}. It requires $\Gamma=\R$ and
the intersection property for chains of balls in $K$ with bounded
valuation thresholds. For bounded thresholds, density allows the
centers of balls in $\Kc$ and a common point of such balls to be
approximated in $K$ beyond all the thresholds. Chains with unbounded
thresholds have a common point in $\Kc$ by completeness.

To our knowledge, the upper bound of three is new even for noncoherent
$V[[T]]$ in rank one. Theorem~\ref{thm:main} gives the exact value
for all lifts under its hypotheses, both before and after inverting
$\pi$. The cyclic pair in Proposition~\ref{prop:trace} determines
both the common annihilator of third Tor and the entire locus where
the weak dimension is three.

\subsection*{Coherence of Witt rings}
Kedlaya~\cite[Theorem 1.2]{Ked} proved noncoherence of $W(V)$ when
the nontrivial value group is not order-isomorphic to $\R$.
For complete fields with $\Gamma=\R$, Wang~\cite[Theorems 1.1,
3.1 and 4.1]{Wang} settled the coherence and GCD questions for
$V[[T]]$ and, when $K$ is perfect of characteristic $p$, for $W(V)$.
He also proved a positive result for general lifts. His Remark~4.3
extends the negative direction for the two rings to fields admitting
a chain of balls with bounded valuation thresholds and empty
intersection. We use Wang's method of stable images. The uniform
lower bound in \eqref{eq:lattice} allows $K$ to be incomplete.
A related bound appears in \cite[Section 3]{AJW} for power series.

We know of no earlier coherence criterion for $W(V)[1/p]$ covering
all the valued fields in Corollary~\ref{cor:witt}. When the criterion
fails, the same two elements generate principal ideals whose intersection
cannot be generated by a countable set in either ring.

\subsection*{Ordinary ideal multiplication}
To our knowledge, Theorem~\ref{thm:deep} gives the first proof of
the ordinary multiplication isomorphism for $W(\m)$ in the full
generality of Kedlaya's question. Morrow~\cite[p.~20, footnote 21]{Morrow}
distinguishes the ideal generated by Teichm\"uller lifts of elements
of $\m$ from $W(\m)$ and compares them after $p$-adic completion.
Pridham~\cite[Section 3.2]{Pridham} works modulo $p^n$, and
Zelich~\cite[Theorem 3.3]{Zelich} constructs compatible idempotent
ideals in truncated Witt rings. These comparisons leave open the
kernel of ordinary multiplication at infinite length.

Gabber and Ramero~\cite[Section 2.1.1]{GR} require flatness of the
tensor square for parts of almost ring theory. In the countably
coinitial case, Theorem~\ref{thm:deep} gives a concrete instance
of derived idempotence without flatness, a phenomenon discussed
in \cite[Section 4, example (6)]{HS}.

\subsection*{Strategy}
A quadratic identity lets us gain two powers of $\pi$ in the
remainder while spending one on elimination. In Section~\ref{s:mult}
this produces a common regular pair controlling the kernel of
multiplication in the countably coinitial case. Its matrix analogue
in Theorem~\ref{thm:factor} factors scalar maps through a common
free module of rank $2r$. A flat resolution of $J$ then bounds
the flat dimension of second syzygies. Two complementary colon
ideals give the matching lower bound in Section~\ref{s:bad}.

\section{The intersection of the powers of the maximal ideal}\label{s:deep}
Throughout Sections~\ref{s:deep} and~\ref{s:mult} assume the hypotheses
of Theorem~\ref{thm:deep}. For $\bar a\ne0$ write
$w(a)=v(\bar a)$, and set $w(a)=+\infty$ otherwise.
The $\pi$-adic order of a nonzero element is finite and additive on
products, by regularity of $\pi$ and integrality of $V$. Thus $A$
is a domain. The geometric series for $(1-\pi a)^{-1}$ shows that
$A$ is local with maximal ideal $\n$. An element with nonzero reduction
preserves $\pi$-adic order under multiplication. Its principal ideal
is closed and $\pi$-saturated, meaning that it contains $b$ whenever
it contains $\pi b$. Indeed, multiplication reflects Cauchy sequences,
and cancellation modulo $\pi$ gives saturation. Also $A_{(\pi)}$
is a discrete valuation ring with residue field $K$.

\begin{lemma}[Prescribing first coefficients]\label{lem:contract}
Let $C_i\in A$ have nonzero reductions and let $a_i\in V$ be nonzero,
for $i\ge0$. Suppose
\[
       v(a_i)\ge w(C_i)+2v(a_{i+1}).
\]
Choose lifts $b_i$ of $a_i$ and $u_i$ of $a_i/(\bar C_i a_{i+1}^2)$.
For any $t_i\in A$ there is a unique sequence lifting the $a_i$ with
\[
 R_i=C_i R_{i+1}\bigl(\pi t_i+u_i(2b_{i+1}-R_{i+1})\bigr).
\]
\end{lemma}
\begin{proof}
Iterate the right sides simultaneously starting with $b_i$.
They preserve the prescribed reductions. At position $i$ the
difference on inputs $z,z'$ is
\[
 C_i(z-z')\bigl(\pi t_i+u_i(2b_{i+1}-z-z')\bigr).
\]
The last factor is in $\pi A$, so each iteration gains one digit
uniformly in $i$. Completeness gives a solution and separatedness
gives uniqueness.
\end{proof}

\begin{lemma}\label{lem:dvr}
The image of $J$ in $V$ is $\m$, and $\n^q=J+\pi^q A$ for $q\ge1$.
The quotient $Q$ is a complete discrete valuation ring. In particular
$J$ is closed and $\pi$-saturated.
\end{lemma}
\begin{proof}
Given $0\ne a_0\in\m$, choose $a_{i+1}$ with
$0<2v(a_{i+1})<v(a_i)$. To find such a value for $\alpha=v(a_i)$,
choose $0<\beta<\alpha$ and use the absence of a least positive
element to choose a positive value below both $\beta$ and $\alpha-\beta$.
Use Lemma~\ref{lem:contract} with $C_i=1,t_i=0$. Every $R_i$ lies in
$\n$, as does its displayed multiplier of $R_{i+1}$. Substituting
arbitrarily often shows $R_0\in J$. This proves the assertion about
the image. Expand $\n^q=(J+\pi A)^q$ and use $J\subseteq\n^q$ for
the reverse inclusion.

If $\pi^r\in\n^{r+1}$, take a finite sum of products witnessing it.
Choose $d\in\n$ with positive finite $w(d)$ no larger than the
finite weights of any of the factors in $\n$. All such factors lie in
$(d,\pi)$, so $\pi^r\in(d,\pi^{r+1})$. Saturation of $(d)$ gives
$1\in(d,\pi)$, a contradiction. The maximal ideal of $Q$ is therefore
generated by $\pi$, all its powers are nonzero, and they have zero
intersection. Every nonzero element is a unit times a power of $\pi$,
so $Q$ is a discrete valuation ring. Each $\n^q$ is open and closed.
Hence $J$ is closed, and $Q$ is complete by successively adjusting
representatives of a compatible sequence by elements of $J$.
\end{proof}

\begin{lemma}[Finite divisibility]\label{lem:finite}
For any finite $S\subset J$ and $k',N\ge1$,
\[
                   S\subseteq d^{k'}A+\pi^N A
\]
for every $d\in A$ of sufficiently small, strictly positive weight.
One may take $d\in J$.
\end{lemma}
\begin{proof}
Write the given elements as sums of products of $N+k'-1$ elements of
$\n$. As above, all the factors lie in $(d,\pi)$ for sufficiently
small positive $w(d)$. Every term in the expansion contains either
$N$ copies of $\pi$ or $k'$ copies of $d$. Apply Lemma~\ref{lem:dvr}
to choose the lift in $J$.
\end{proof}

In the Witt case the natural map to $W(k)$ is onto, kills $J$ by
separatedness, and sends $\pi=p$ to a uniformizer. The induced
surjection of discrete valuation rings is therefore an isomorphism.
For power series the same proof gives $J=\m[[T]]$, the series
with all coefficients in $\m$. If $\Gamma_{>0}$ has a countable
coinitial subset, the values of the nonzero coefficients of such a
series need not have a common positive lower bound.

\begin{lemma}[Two digits per step]\label{lem:digits}
Let $T$ be a $\pi$-adically complete separated module on which $\pi$
acts injectively and for which $T/\pi T$ is torsion-free over $V$.
Let $d_i\in J$ have nonzero reductions. Suppose that for $f\in T$
and $i\ge0$,
\begin{equation}\label{eq:preserve}
 \begin{split}
 f&\in d_i^3 T+\pi^{2i+2}T,\\
 d_j&\in d_i^3 A+\pi^{2i+2}A\quad(0\le j<i).
 \end{split}
\end{equation}
For any $E_i\in\End_A(T)$ congruent to $d_i\id$ modulo $\pi$,
there exist $c_i\in d_i T$ with
\[
            f=\sum_{i\ge0}\pi^{2i} E_i c_i .
\]
\end{lemma}
\begin{proof}
Suppose that the remainder after indices $j<i$ is $\pi^{2i}r_i$.
It belongs to $d_i^3T+\pi^{2i+2}T$ since every earlier correction
retained a factor $d_j$. The map $d_i^3$ is injective on
$T/\pi^a T$ for each $a$, by induction on $a$ using the assumption
on $T/\pi T$. Consequently $r_i=d_i^3 h_i+\pi^2 l_i$.
With $D_i=d_i\id$, put $c_i=d_i(2D_i-E_i)h_i$.
Then
\[
 D_i^3-E_iD_i(2D_i-E_i)=D_i(D_i-E_i)^2
\]
maps $T$ into $\pi^2 T$. This starts with $r_0=f$ and improves
the order by two at every step, proving the formula. Only the scalar
$D_i$ has to commute with $E_i$.
\end{proof}

\section{Two common factors and the tensor square}\label{s:mult}

If there is no countable coinitial set, use the finite-product
expressions in Lemma~\ref{lem:finite} for $k'=2$ and all $N$. The
positive values of the factors involved form a countable set.
There is a positive value strictly below all of them. Choose one
$d\in J$ of this weight. Closedness of $d^2A$ gives $S\subset d^2A$.
Thus $J$ is a directed union of nonzero principal ideals and is flat.
It is idempotent, and tensoring $J\hookrightarrow A$ with $J$ proves
injectivity of multiplication.

Assume now that $\Gamma_{>0}$ has a countable coinitial set.
For a finite $S\subset J$, choose $d_i\in J$
with $\alpha_i=w(d_i)$ positive, finite and coinitial, with
$2\alpha_{i+1}<\alpha_i$, such that \eqref{eq:preserve} holds for
$T=A$ and every $f\in S$. This is possible by applying
Lemma~\ref{lem:finite} at stage $i$ to $S\cup\{d_0,\ldots,d_{i-1}\}$
and imposing also the $i$-th coinitial bound.

\begin{proposition}\label{prop:pair}
There is an $A$-regular sequence $x,y\in J$ such that $S\subset xJ+yJ$.
\end{proposition}
\begin{proof}
Choose $u_i$ lifting $\bar d_i/\bar d_{i+1}^2$. Solve
\begin{equation}\label{eq:scalar}
 x_i=u_i(2d_{i+1}-x_{i+1})x_{i+1}+\pi x_{i+2},
              \qquad \bar x_i=\bar d_i .
\end{equation}
The difference estimate of Lemma~\ref{lem:contract} still gains
one digit because the added shift is multiplied by $\pi$. Each $x_i$
is in $\n$, and if all $x_i$ belong to $\n^q$, the equation puts
all of them in $\n^{q+1}$. Hence $x_i\in J$.

Write $b_i=u_i(2d_{i+1}-x_{i+1})$. The rows
\[
 R_0=(1,0),\quad R_1=(0,\pi),\qquad
 R_{i+2}=\pi R_i-b_i R_{i+1}
\]
satisfy $R_i(x_0,x_1)^{\mathsf t}=\pi^i x_i$.
Apply Lemma~\ref{lem:digits} with $E_i$ multiplication by $x_i$.
For each $f\in S$ the row $\sum_i\pi^i c_i R_i$ converges in $J^2$
(here the Cartesian square) and its product with the indicated column
is $f$. Put $x=x_0$ and $y=x_1$.

We check that
\begin{equation}\label{eq:ratio}
 \{z\in\Frac A:xz,yz\in A\}=A.
\end{equation}
Indeed $z\in D=A_{(\pi)}$ since $x$ has nonzero reduction.
By the row identities $\pi^i x_i z\in A$, whence $x_i z\in A$
since $\pi^iD\cap A=\pi^i A$. If the image of $z$ in $K$ is
nonzero, its value is at least $-\alpha_i$ for every $i$, so it is
nonnegative. Lift this residue (or zero) to $a_0\in A$. The element
$(z-a_0)/\pi$ still has all $x_i$-multiples in $A$, by the same
contraction of ideals from $D$. Iterate. The resulting expansion
converges in $A$ and equals $z$ by separatedness of $D$.
Finally $yu=xv$ implies $u/x=v/y\in A$, proving regularity.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:deep}]
In the countably coinitial case Proposition~\ref{prop:pair} gives
$J^2=J$. To see why this gives $a\otimes b=b\otimes a$ in
$J\otimes_A J$, first take $a=uv$. Then
$uv\otimes b=u\otimes vb=ub\otimes v=b\otimes uv$. Additivity gives the claim.
Given a finite sum in the multiplication kernel, apply the proposition
to all its left factors at once. The sum becomes $x\otimes s+y\otimes t$
with $xs+yt=0$. Regularity gives $(s,t)=a(-y,x)$, so symmetry makes
the tensor zero. This argument uses only algebraic tensors. All limits
were taken in the coefficients before forming the tensor.

The ideals $L=(x,y)$ furnished by the proposition are directed under
inclusion and have union $J$, since the proposition applies to
singletons and to the union of any two generating pairs. Each has a presentation
\[
       0\longrightarrow A\xrightarrow{(-y,x)}
       A^2\xrightarrow{(x,y)}L\longrightarrow0.
\]
Tensoring this resolution with $J$ preserves injectivity on the left.
Filtered colimits therefore give $\fd_A J\le1$ and
$\Tor_i^A(J,J)=0$ for $i>0$. In the other case flatness was proved
above. In either case tensor the triangle $J\to A\to Q$ first with $J$
and then with $Q$, in the derived sense. This gives
\begin{equation}\label{eq:idem}
             J\dbt_A Q=0,\qquad Q\dbt_A Q\simeq Q .
\end{equation}

For a regular pair as above, tensor the Koszul resolution of $A/L$
with $J$. The degree-one cycles are $A(-y,x)$ and the boundaries
are $J(-y,x)$. Thus $\Tor_1^A(A/L,J)\simeq Q$, and dimension
shifting gives $\Tor_2^A(A/L,Q)\simeq Q$. These witnesses also
survive after inverting $\pi$. When $J$ is flat, $\fd_A Q\le1$,
and any nonzero $a\in J$ gives $\Tor_1^A(A/aA,Q)=Q$. This proves
the dimension assertions.
\end{proof}

\begin{remark}\label{rem:bms}
In the setting of Bhatt, Morrow and Scholze~\cite[Section 9.2,
p.~319]{BMS}, the tilt of the base field is a perfect rank-one
field. Thus $J$ here is their ideal $W(\m^\flat)$, where
$\m^\flat$ denotes the maximal ideal of the tilted valuation ring.
For the ordinary ideal product, Proposition~\ref{prop:pair} gives
$W(\m^\flat)^2=W(\m^\flat)$. This conflicts with the sentence
immediately preceding Lemma~9.12 on p.~327 of \cite{BMS}.
Our observation concerns that sentence alone. We see no conflict
with the conclusion of Lemma~9.12. Moreover,
$\fd_A(J\otimes_A J)=1$ by Theorem~\ref{thm:deep}, so the flatness
condition used in \cite{GR} from (2.5.14) onwards still fails.
The question on p.~329 of \cite{BMS} concerns a single product.
Theorem~\ref{thm:cyclo} shows how the answer depends on the field.
\end{remark}

\section{Factoring scalar maps through finite free modules}\label{s:upper}
For the rest of this section $\Gamma\subseteq\R$ is dense.
A $V$-submodule of $K^r$ is bounded if it is contained in $a^{-1}V^r$
for some $0\ne a\in V$. We consider $\pi$-adically complete and
separated $A$-modules $L$ satisfying both conditions below.
\begin{enumerate}
\item $\pi$ acts injectively, and $E=L/\pi L$ is a bounded submodule
      of $K^r$ spanning $K^r$.
\item $L_{(\pi)}$ is finite free of rank $r$ over $A_{(\pi)}$.
\end{enumerate}
Such $L$ is torsion-free over $A$. For an element of $A$ with
nonzero reduction, injectivity follows first modulo $\pi$, then
modulo every power, and finally on $L$. Remove any power of $\pi$
from a general nonzero scalar. In particular $L$ has rank $r$ over $A$.
The case $r=0$ gives $L=0$.

\begin{lemma}\label{lem:multiples}
If $E=\m E$, then $L=JL$.
\end{lemma}
\begin{proof}
Reduction and Lemma~\ref{lem:dvr} give $L=JL+\pi L$, hence
$L=JL+\pi^N L$ for every $N$. Fix $f\in L$. At step $i$ use
$N=2i+2$ and write the $JL$ term as a finite sum. Apply
Lemma~\ref{lem:finite} to its coefficients in $J$ and all previously
chosen $d_j$. This yields \eqref{eq:preserve} with $T=L$. Impose
also $2w(d_{i+1})<w(d_i)$ and take the weights coinitial.
Run \eqref{eq:scalar} for these $d_i$ and apply Lemma~\ref{lem:digits}
with $E_i=x_i\id_L$. The same integral rows express $f$ as
$x_0l_0+x_1l_1$ with $l_0,l_1\in L$. The last two coefficients
converge by completeness of $L$. This removes the need for any
closedness assumption on $JL$.
\end{proof}

\begin{lemma}[Lifting linear forms]\label{lem:forms}
The image of $\Hom_A(L,A)$ in $\Hom_V(E,V)$ contains
$\m\Hom_V(E,V)$. For every $\epsilon>0$ there are
\[
 e:A^r\longrightarrow L,\qquad g:L\longrightarrow A^r,\qquad d\in J
\]
with $0<w(d)<\epsilon$ and $eg=d\id_L$, $ge=d\id_{A^r}$.
\end{lemma}
\begin{proof}
For each nonzero $c\in\m$, multiplication by $c$ on $E$ factors
through $V^r$. In fact the nonzero determinants of $r$ columns in
$E$ have values bounded below. Choose a matrix $U$ of such columns
with determinant value less than the infimum plus $v(c)$. Cramer's
rule gives $cU^{-1}E\subseteq V^r$. This factorization shows that
$\m$ kills $\Ext^1_V(E,V)$ by contravariance.

Put $D_n=\Hom_A(L,A/\pi^n A)$. The obstruction to lifting from $D_n$
to $D_{n+1}$ lies in
\[
          \Ext^1_A(L,V)\simeq\Ext^1_V(E,V).
\]
Indeed a free resolution of $L$ stays exact in positive degrees
modulo $\pi$, by the length-one resolution of $V$ and injectivity of
$\pi$ on $L$. Thus the image of $D_{n+1}$ contains $JD_n$. Since
$J^2=J$, the maps $JD_{n+1}\to JD_n$ are surjective. Passing to
the inverse limit proves the first assertion, with no finite
presentation hypothesis on $L$.

For $r>0$ take $c,c'\in\m$ of small positive values.
Lift $U$ columnwise to $e$ and $c'cU^{-1}$ on $E$ rowwise to
$G:L\to A^r$. Put $T=Ge$. Its reduction is $c'c$ times the identity.
For $b\in J$ of small positive weight set
\[
                g=b\,\operatorname{adj}(T)G,\qquad d=b\det T.
\]
Then $ge=d\id$, and $eg=d\id$ follows over $\Frac A$ by equal ranks
and descends by torsion-freeness. The weight is
$w(b)+r(v(c)+v(c'))$, which can be made arbitrarily small. The
zero module is immediate.
\end{proof}

\begin{theorem}[Uniform free factorization]\label{thm:factor}
Suppose $L$ satisfies the two conditions above and $E=\m E$.
For every finite $S\subset J$ there are maps $Z_0,Z_1:A^r\to L$
such that for each $j\in S$ one has
\begin{equation}\label{eq:free}
            j\id_L=Z_0 H_{0,j}+Z_1 H_{1,j},
             \qquad H_{0,j},H_{1,j}:L\longrightarrow A^r.
\end{equation}
In particular, the same map $A^{2r}\to L$ works for the entire family.
\end{theorem}
\begin{proof}
Write $P=A^r$. Inductively choose triples $(e_i,g_i,d_i)$ as in
Lemma~\ref{lem:forms}, making the weights small enough for
\eqref{eq:preserve} with $T=A$ and all $j\in S$. We can also arrange
matrices $V_i\in\End_A(P)$ with
\begin{equation}\label{eq:arrange}
               e_i\equiv d_{i+1}e_{i+1}V_i\pmod\pi .
\end{equation}
Indeed, after $e_i$ is fixed, its finitely many reduced columns
belong to $cE$ for one $0\ne c\in\m$, since $\m E=E$ and finitely
many coefficients in a valuation domain have a common divisor of
positive value. Require $2w(d_{i+1})\le v(c)$. Then
\[
 c E\subseteq\bar d_{i+1}^{\,2}E
       \subseteq \bar d_{i+1}\bar e_{i+1} V^r
\]
by $e_{i+1}g_{i+1}=d_{i+1}\id_L$. Lift the resulting coordinate
matrix. The divisibility requirements at each step are finite.

We solve simultaneously, with $Z_i\equiv e_i\bmod\pi$,
\begin{equation}\label{eq:mat}
 Z_i=(2e_{i+1}-Z_{i+1})g_{i+1}Z_{i+1}V_i+\pi Z_{i+2}.
\end{equation}
For the triple $(e,g,d)$ at index $i+1$ the exact identity
\begin{equation}\label{eq:reflect}
           (e-h)g(e+h)=de-hgh
\end{equation}
uses both scalar identities in Lemma~\ref{lem:forms}. Thus the
specified residues are preserved. If $h,k$ are in $\pi\Hom_A(P,L)$
and their difference is divisible by $\pi^n$, the difference
$hgh-kgk=(h-k)gh+kg(h-k)$ is divisible by $\pi^{n+1}$.
This proves contraction on the prescribed residue classes, and
$\Hom_A(P,L)$ is complete. In particular there is no commutativity
assumption on the matrices.

Expand the right side of \eqref{eq:mat} as written with
$Z_{i+1}=e_{i+1}+h$. To eliminate variables we need the factor on
the \emph{left} to be $Z_{i+1}$. This follows from
\[
 (2e-Z)gZ=2d Z-ZgZ=Zg(2e-Z).
\]
Consequently $Z_i=Z_{i+1}U_i+\pi Z_{i+2}$ with
$U_i=g_{i+1}(2e_{i+1}-Z_{i+1})V_i$.
Inductively $\pi^i Z_i=Z_0P_i+Z_1Q_i$ for matrices on $P$.
The block columns $R_i=(P_i,Q_i)^{\mathsf t}$ start at
$(1,0)^{\mathsf t},(0,\pi)^{\mathsf t}$ and satisfy
$R_{i+2}=\pi R_i-R_{i+1}U_i$. The order of multiplication matters.

Finally take $T=\End_A(L)$. It is complete and separated for
the uniform $\pi$-adic filtration. Indeed maps with image in
$\pi^n L$ are exactly $\pi^n T$ by unique division, and a uniform
Cauchy sequence has a pointwise linear limit with the same uniform
bounds. Also $T/\pi T$ embeds into $\End_V(E)$, hence is torsion-free.
Apply Lemma~\ref{lem:digits} to $j\id_L$, using as $E_i$ left
multiplication on $T$ by $Z_i g_i$. The congruences hold because
$Z_i g_i\equiv d_i\id_L\bmod\pi$. We obtain
\[
 j\id_L=\sum_i\pi^{2i}Z_i g_i c_i,\qquad
 \binom{H_{0,j}}{H_{1,j}}=\sum_i\pi^i R_i g_i c_i .
\]
The second series converges uniformly in $\Hom_A(L,P\oplus P)$.
Substitution proves \eqref{eq:free}.
\end{proof}

\begin{theorem}[Second syzygies]\label{thm:syzygy}
For every kernel $L$ of a map between finite free $A$-modules,
\[
 \fd_A L\le1,\qquad J\Tor^A_1(L,N)=0\quad\text{for every module }N .
\]
For every $0\ne j\in J$ the module $L[1/j]$ is finite projective.
\end{theorem}
\begin{proof}
The kernel $L\subseteq A^m$ is closed and $\pi$-saturated. Its
intrinsic $\pi$-adic filtration agrees with its induced filtration.
Thus $L$ is complete, $E$ embeds into $V^m$, and
$L_{(\pi)}$ is finite free over the discrete valuation ring $A_{(\pi)}$.
Its reduction is $E\otimes_V K$, proving the required rank equality.
Choose coordinates on this subspace by a nonsingular projection to
$r$ coordinates. This also proves boundedness. Moreover
\begin{equation}\label{eq:qtor}
                     \Tor_i^A(Q,L)=0\quad (i>0)
\end{equation}
by shifting twice to the cokernel and using $\fd_A Q=2$.

We explain why the two module conditions and \eqref{eq:qtor} persist
when we remove a free direction. First $L/JL$ is torsion-free over $Q$.
Indeed, by associativity and \eqref{eq:qtor},
\[
 k\dbt_Q(L/JL)\simeq k\dbt_A L\simeq k\dbt_V E .
\]
The latter is concentrated in degree zero because a torsion-free
module over a valuation domain is flat (it is a filtered union of
finite free submodules). Over the discrete valuation ring $Q$ this
gives the desired injectivity of $\pi$.

If $E\ne\m E$, choose $u\in L$ reducing to $e\notin\m E$.
Then $K e\cap E=Ve$, since a coefficient of negative value would
make $e$ divisible in $E$ by a nonunit. The map $A\to L$, $a\mapsto au$,
preserves $\pi$-adic order, so has closed saturated image. Its quotient
$L'$ is complete and separated with injective $\pi$ and reduction
$E/Ve$, bounded in $K^r/Ke$ by linear projection. After localization
at $(\pi)$ the nonzero reduction of $u$ makes it part of a basis.
The rank thus decreases by one. Also $u$ is nonzero modulo $\n L$,
so the map $Q\to L/JL$ is injective by torsion-freeness.
The Tor sequence for $0\to A\to L\to L'\to0$ gives
\eqref{eq:qtor} for $L'$. In particular its quotient by $J$ is
again torsion-free. This procedure terminates after at most $r$ steps.

Write $L_*$ for the last module. Its reduction equals its product
with $\m$, so Lemma~\ref{lem:multiples} and \eqref{eq:qtor} give
$Q\dbt_A L_*=0$. Hence $J\dbt_A L_*\simeq L_*$. For
$D=L_*\dbt_A N$, the ideal $J$ kills $H_i(D)$ for $i>0$ because
Theorem~\ref{thm:factor} factors each such scalar action through
a finite free module. For every $Q$-module $T$, \eqref{eq:idem} implies
$J\dbt_A T=0$ by associativity. Now a flat resolution of $J$ of
length one gives short exact sequences
\[
 0\to J\otimes_A H_i(D)\to H_i(J\dbt_A D)
 \to\Tor_1^A(J,H_{i-1}(D))\to0 .
\]
These follow by tensoring $D$ with the two flat terms and taking
the homology sequence. For $i\ge2$ both ends vanish. The middle
term equals $H_i(D)$, proving $\fd_A L_*\le1$.

At each preceding step the first Tor of the earlier module injects
into that of the later module and the higher ones agree. This gives
both assertions for $L$. After inverting $j$, the identity of $L_*[1/j]$
factors through a finite free module by \eqref{eq:free}. All preceding
extensions then split after localization, proving the last assertion.
\end{proof}

\begin{corollary}\label{cor:upper}
One has $\wdim A\le3$ and $J\Tor_3^A(U,V')=0$ for all $U,V'$.
Moreover $A[1/j]$ is coherent for each nonzero $j\in J$.
\end{corollary}
\begin{proof}
For a finitely presented $U$, shift twice to a finite matrix kernel.
Every module is a filtered colimit of finitely presented modules,
and Tor commutes with these colimits. For coherence clear the
denominators in a finite matrix and use Theorem~\ref{thm:syzygy}.
\end{proof}

\section{Coherence and bounded lifting}\label{s:positive}
We recall that a commutative ring is coherent if every finitely
generated ideal is finitely presented, equivalently if kernels of all
finite matrices are finitely generated. We first isolate a
localization argument independent of valuations.

\begin{proposition}[Bounded denominators]\label{prop:den}
Let $R$ be complete and separated for a regular nonunit $t$, with
$R/tR$ coherent. Let $L\subset R^m$ be a closed $t$-saturated
submodule. Then conditions (1)--(3) below are equivalent.
\begin{enumerate}
\item $L$ is finitely generated.
\item $L[1/t]$ is finitely generated over $R[1/t]$.
\item $L[1/t]$ is countably generated over $R[1/t]$.
\end{enumerate}
In particular $R$ is coherent if and only if $R[1/t]$ is coherent.
\end{proposition}
\begin{proof}
Only the last implication back to the first needs proof. Lift
countably many generators after clearing denominators and let $N_s$
be the submodule generated by the first $s$. Saturation gives
$L\cap t^nR^m=t^n L$. Hence $L$ is a complete metrizable group and
\[
            L=\bigcup_{s,d\ge0}\{u\in L:t^d u\in N_s\}.
\]
The closures of these subgroups cover $L$. By Baire's theorem one
closure contains a neighborhood of zero and therefore $t^cL$ for some
$c$. Thus $t^h L\subseteq\overline{N_s}$ for $h=c+d$. Write
$N_s=\Psi R^s$. For each $u=u_0\in L$ choose successively
$t^h u_i=\Psi a_i+t^{h+1}u_{i+1}$. Summing after multiplication by
$t^i$ gives $t^h u=\Psi(\sum_{i\ge0}t^i a_i)$. In particular
$t^h L\subseteq N_s$ holds without a closure. This is the open
mapping argument in the present setting, cf.~\cite{Henkel}.

For a finitely generated submodule $N=\Psi R^s\subset R^m$,
the submodule $(N:t)=\{u:tu\in N\}$ is finitely generated. Lift
a finite set of generators of $\ker(\Psi\bmod t)$ and adjoin
$t$ times the standard basis of $R^s$. These generate
$\Psi^{-1}(tR^m)$. Their images divided by $t$ generate $(N:t)$.
Iterate $h$ times. Since $L$ is saturated,
$(N_s:t^h)=L$. This argument requires coherence only modulo $t$.
Kernels of matrices are closed and saturated, and denominators
of a finite matrix can be cleared simultaneously.
\end{proof}

We will also use that $R/t^s$ is coherent for all $s$ in this
proposition. Here is the direct argument. For a matrix $\Phi:R^m\to R^n$,
we prove finite generation of $\Phi^{-1}(t^s R^n)$ by induction
starting from $\Phi^{-1}(R^n)=R^m$ at $s=0$. If its generators are the columns of $\Psi$,
write $\Phi\Psi=t^s D$. Then
$\Phi^{-1}(t^{s+1} R^n)=\Psi(D^{-1}(t R^n))$, which is finitely
generated by the same one-step calculation. Reduce modulo $t^s$.

\begin{lemma}[Bounded intersections]\label{lem:bounded}
Assume \eqref{S}. Let $P$ be a finite free $V$-module and
$M_i$ a decreasing sequence of finitely generated submodules between
$aP$ and $P$, where $a\ne0$. Every nested sequence of nonempty
cosets of the $M_i$ in $P$ has nonempty intersection, and
$\bigcap_i M_i$ is finite free.
\end{lemma}
\begin{proof}
In rank one the cosets are closed balls with valuation thresholds
between $0$ and $v(a)$. A point in their intersection in $\Kc$
can be approximated by a point of $K$ to valuation greater than
$v(a)$. The intersection ideal is principal because the supremum
of the thresholds lies in $\Gamma$.

In higher rank project to the first coordinate and choose a common
coordinate there. The fibers are cosets of the intersections with
the other coordinates. These submodules are finitely generated by
coherence of $V$ and contain the corresponding $a$-multiple.
Induction gives a common point. This also shows that projection of
the intersection of the modules equals the intersection of the
projections. Lift a generator of the latter and add generators
of the kernel intersection. The resulting finite torsion-free module
over $V$ is free.
\end{proof}

\begin{proposition}\label{prop:good}
Under \eqref{S} every finite matrix kernel over $A$ or $B$ is finite
free. Both rings are coherent GCD domains of weak dimension two.
\end{proposition}
\begin{proof}
For $\Phi:A^m\to A^n$ let $L$ be its kernel, $L_s$ its kernel
modulo $\pi^s$, and $\Lambda_s\subseteq V^m$ the reduction of $L_s$
modulo $\pi$. Put $\Lambda=\im(L\to V^m)$. The $\Lambda_s$ are
finitely generated by coherence at finite thickness, since $V$ is
coherent. They decrease and contain $\Lambda$.

Over $\Frac A$ choose a generalized inverse of $\Phi$ by taking a
section on its image and extending by zero on a complement. Clear
denominators to obtain $D$ over $A$ with
$\Phi D\Phi=\pi^e b\Phi$, where $\bar b\ne0$.
For $\Phi u\in\pi^{e+1}A^n$, the vector
$b u-\pi^{-e}D\Phi u$ is integral, is in $L$, and reduces to
$\bar b\bar u$. Thus for $P=\Lambda_{e+1}$ we have
\begin{equation}\label{eq:lattice}
          \bar bP\subseteq\Lambda\subseteq\Lambda_s\subseteq P
                      \quad(s\ge e+1).
\end{equation}
Here $P$ is finite free over $V$. The uniform lower bound in
\eqref{eq:lattice} is what permits an incomplete ground field.

To see that $\Lambda=\bigcap_s\Lambda_s$, put
$E_r=\bigcap_{s\ge r}\im(L_s\to L_r)$. Fix $u\in E_r$.
The possible lifts to $L_{r+1}$ that come from $L_s$, for $s>r$,
are nonempty nested cosets. Under the identification
$\pi^r A^m/\pi^{r+1}A^m\simeq V^m$, their difference modules
are $\Lambda_{s-r}$.
Indeed the difference of two solutions agreeing at depth $r$ is
$\pi^r$ times a solution modulo $\pi^{s-r}$, and conversely.
Translate by one representative at $s=r+e+1$ and identify that
layer with $V^m$. By \eqref{eq:lattice} and
Lemma~\ref{lem:bounded}, all later cosets have a common point.
Thus $E_{r+1}\to E_r$ is onto. Compatible lifts give a solution
over $A$ by completeness. This proves the equality, and the same
lemma gives a finite basis of $\Lambda$.

Since $L$ is saturated, $L/\pi L=\Lambda$. Lift the basis to $L$,
subtract combinations to match successive residues, and sum the
coefficients in $A$. This generates $L$. A nontrivial relation,
divided by the highest common power of $\pi$, would contradict
independence modulo $\pi$. The assertion over $B$ follows by clearing
denominators and localizing. Applying this result to $(x,-y)$ with
$x,y$ nonzero gives a free rank-one intersection $(x)\cap(y)$,
the standard lcm criterion for a GCD domain.

Finite presentations now give resolutions of length at most two,
hence the same bound on weak dimension by filtered colimits. The
nonzero second Tor with $Q$ in the proof of Theorem~\ref{thm:deep}
survives in $B$, giving equality in both rings.
\end{proof}

\section{Divisibility conditions with an unattained bound}\label{s:bad}
We now build the cyclic modules detecting third Tor. The construction
uses no multiplicative section of the residue map. We continue to
assume $\Gamma\subseteq\R$ dense.

\begin{lemma}[Separation]\label{lem:sep}
Let $D=\pi t+be$ with $t$ a unit and $w(b),w(e)$ finite and positive.
If $0<w(D')\le w(b)$, then $\pi\in(D,D')$.
If each of finitely many elements with nonzero reductions has this
separation property with every other one, their principal ideals
intersect in the product ideal.
\end{lemma}
\begin{proof}
Write $b=D'a+\pi c$ by comparing residues. Then $D$ is congruent
to $\pi(t+ce)$ modulo $D'$, with $t+ce$ a unit. If $\pi\in(D,D')$,
multiplication by $D'$ modulo $D$ is injective by $\pi$-saturation.
This proves the assertion for a finite family by successive cancellation.
The same cancellation works if the sum contains only a power of $\pi$.
\end{proof}

\begin{proposition}[A missing endpoint]\label{prop:obstruct}
If \eqref{S} fails, there exist positive real numbers $r_i$ with
$r_{i+1}<10^{-5}r_i$ and elements
\[
 C_i=\pi t_i+b_i e_i,\qquad
 t_i\in A^\times,\quad w(b_i)>.4r_i,\quad w(e_i)>0,\quad
            .997r_i<w(C_i)\le r_i .
\]
Writing $c_i=w(C_i)$, $s=\sum_{i\ge0}c_i$, and
$B_n=\prod_{i<n}C_i$, there is no $D\in\bigcap_n B_n A$
with $w(D)=s$.
\end{proposition}
\begin{proof}
First suppose $\Gamma\ne\R$. Choose any scales $r_i$ as above
and $s_0\in(.998r_0,.999r_0)\setminus\Gamma$. This is possible
since a proper subgroup cannot contain an interval.
Use density to choose $c_i\in\Gamma$ successively with
$s_{i+1}=s_i-c_i\in(.998r_{i+1},.999r_{i+1})$.
Then $\sum c_i=s_0$ and the required inequalities hold.
Split each $c_i$ into two values greater than $.4r_i$ and lift
elements with these values to $b_i,e_i$. Set $t_i=1$.
There is no such $D$ because $s_0$ is not a value.

Now suppose $\Gamma=\R$ and $\Kc$ is not spherically complete.
Take a nested family of nonempty closed balls with empty intersection
in $\Kc$. The supremum $s$ of their valuation thresholds is finite,
since an unbounded cofinal sequence would give a Cauchy sequence of
centers. There is no largest threshold. By translation, scaling,
and restriction to a cofinal subfamily, take $s>0$ and all centers
integral. Each ball can be centered in $K$ by density.

Choose centers $\gamma_i\in V$ for $i\ge1$, using smaller and smaller
balls. After choosing $\gamma_i$, choose the next ball to exclude
$\gamma_i$ and to have threshold arbitrarily close to $s$. Then
$\lambda_i=v(\gamma_{i+1}-\gamma_i)$ is strictly less than the
new threshold, and the same value is obtained with any later
center in place of $\gamma_{i+1}$. Thus $\lambda_i$ increases to $s$.
The balls of centers $\gamma_i$ and thresholds $\lambda_i$ still
have empty intersection since each lies in the original ball
at that stage. By passing to a subsequence we can require
\[
 c_i=s-\lambda_i,\qquad 0<c_1<10^{-6}s,\qquad
                      c_{i+1}<10^{-6}c_i\quad(i\ge1).
\]
Set $c_0=s-\sum_{i\ge1}c_i$, $r_i=c_i$ and $T_i=\sum_{j\ge i}c_j$.
Then $T_{i+1}<2\cdot10^{-5}c_i$ for every $i\ge0$.

To control the second coefficient we first fix an exact reference
product. Apply Lemma~\ref{lem:contract} with outer factors $1$,
$t_i=0$, residue values $T_i$, and lifts $a'_i$ of the selected
residues $a_i$. This gives
\[
 R_i=L_i R_{i+1},\qquad L_i=b_i(2a'_{i+1}-R_{i+1}),\qquad
 w(b_i)=c_i-T_{i+1},\quad w(L_i)=c_i.
\]
In particular $R_0=(\prod_{i=0}^n L_i)R_{n+1}$ exactly. Put
$C_i=L_i+\pi t_i$, with $t_0=1$ and for $i\ge1$ choose units satisfying
\[
                  \bar t_i a_0/\bar L_i=\gamma_{i+1}-\gamma_i .
\]
This is possible since both sides have value $s-c_i$ when $t_i$
is a unit. The displayed estimates on $b_i,e_i$ hold with
$e_i=2a'_{i+1}-R_{i+1}$.

Suppose $D$ is a counterexample. Multiplying it by a unit we can
take $\bar D=a_0$. Thus for every $n$,
\[
 D=R_0+\pi h=B_{n+1}(R_{n+1}+\pi z_n)
\]
for some $h,z_n\in A$, since the specified leading coefficients
agree. Expanding once modulo $\pi^2$ gives
\[
 \bar h=\bar B_{n+1}\bar z_n+
           \sum_{i=0}^n\bar t_i a_0/\bar L_i.
\]
It follows that the fixed point $q=\bar h-a_0/\bar L_0+\gamma_1$
satisfies $v(q-\gamma_{n+1})\ge\sum_{i=0}^n c_i$.
For fixed $j$, choose $n\ge j$ with this sum greater than $\lambda_j$.
Then $v(q-\gamma_j)\ge\lambda_j$. This contradicts the empty
intersection.
\end{proof}

\begin{remark}\label{rem:end}
Under \eqref{S} every sequence of nonzero reductions with summable
weights admits such an endpoint. Indeed choose $\bar D$ of weight
$s$ and consider all the conditions $D\in B_n A$ simultaneously.
If $D_l$ satisfies them modulo $\pi^l$, the possible residues of $z$
for which $D_l+\pi^l z\in B_n A+\pi^{l+1}A$ form a nonempty coset
of $\bar B_n V$ by saturation. These cosets are nested, and their
thresholds are bounded by $s$. Lemma~\ref{lem:bounded} supplies a
common residue. Pass to the limit using closedness of the principal
ideals. This argument needs only $s\in\Gamma$ and spherical
completeness of $\Kc$ for the particular sequence.
\end{remark}

\subsection*{Three elements from one missing endpoint}
Fix the data of Proposition~\ref{prop:obstruct}. Choose
$\alpha_i,\beta_i,\theta_i\in\Gamma$ in the respective intervals
\[
 (1.08,1.09)r_i,\qquad (1.013,1.014)r_i,\qquad (.29,.30)r_i.
\]
Apply Lemma~\ref{lem:contract} twice with outer factors $C_i$
and all parameters $t_i=1$, and then once with outer factors $U_i$
from the first construction. The resulting identities are
\begin{equation}\label{eq:three}
 \begin{aligned}
 X_i&=C_i U_i X_{i+1},& w(X_i)&=\alpha_i,\\
 Y_i&=C_i V_i Y_{i+1},& w(Y_i)&=\beta_i,\\
 Z_i&=U_i W_i Z_{i+1},& w(Z_i)&=\theta_i .
 \end{aligned}
\end{equation}
In these formulas $V_i$ denotes an element of $A$. To check both
the applications of the lemma and the separation we will need, the
table gives open bounds in units of $r_i$. Each factor in the first
column has the form $\pi t+be$ of Lemma~\ref{lem:sep}.
\[
 \begin{array}{c|c|c}
 D&w(D)/r_i&w(b)/r_i\\ \hline
 C_i&(.997,1]&>.4\\
 W_i&(.19,.23)&>.19\\
 U_i&(.079,.094)&>.079\\
 V_i&(.012,.017)&>.012
 \end{array}
\]
Indeed for $U_i$ the weight of $b$ is
$\alpha_i-c_i-2\alpha_{i+1}$ and that of $e$ is $\alpha_{i+1}$.
Replace $\alpha$ by $\beta$ for $V_i$ and replace $(\alpha_i,c_i)$
by $(\theta_i,w(U_i))$ for $W_i$. The estimates follow from
$r_{i+1}<10^{-5}r_i$. In particular each entry separates from every
later entry, also across indices, in the order of this table.

Set $X=X_0$, $Y=Y_0$, $Z=Z_0$ and
\[
 P_n=\prod_{i<n} U_i,\qquad
 H=\bigcap_n P_n A,\qquad M=\bigcap_n B_n A.
\]
Both ideals are closed and $\pi$-saturated.
\begin{lemma}\label{lem:colon}
One has
\[
 H\cap M=XA,\qquad H=(X:Y),\qquad M=(X:Z).
\]
The intersection $(X)\cap(Y)$ is not countably generated, even
after inverting $\pi$.
\end{lemma}
\begin{proof}
By separation, any $a\in H\cap M$ is divisible by $P_n B_n$ for
each $n$. Thus $w(a)\ge\sup_n(\alpha_0-\alpha_n)=w(X)$. Subtract
a multiple of $X$ to cancel the residue, divide by $\pi$ in the
intersection, and repeat. Completeness gives $a\in XA$. The
opposite inclusion follows from \eqref{eq:three}. In particular
$HM\subseteq XA$, $Y\in M$ and $Z\in H$. Multiplication by $Y$
is injective modulo each $U_i$. Indeed all prefix factors through
index $i$ cancel by separation, and $Y_{i+1}$ cancels by its
weight and Lemma~\ref{lem:sep}. Thus $aY\in XA$ forces divisibility
of $a$ by each $U_i$, hence membership in $H$. Cancelling $Z$
modulo each $C_i$ proves the other colon equality.

The infimum of the weights in $(X)\cap(Y)$ is
$\alpha_0+\beta_0-s$. For the lower bound every common multiple is
divisible by $\prod_{i<n} C_i U_i V_i$, whose weight tends to that
number. For the upper bound use $XY/B_n$. If the intersection were
finitely generated, one generator $G$ would have minimum weight.
Successive subtraction and division by $\pi$ as above would give
$(X)\cap(Y)=GA$. Then $D=XY/G$ would have weight $s$, and
$XY/B_n\in GA$ gives $B_n\mid D$ for every $n$, contradicting
Proposition~\ref{prop:obstruct}. Apply Proposition~\ref{prop:den}
to this closed saturated intersection. Localization commutes with
the intersection of these two ideals.
\end{proof}

\subsection*{The trace ideal and the third Tor}
For an ideal $H$ write $\tr(H)=\sum_{f:H\to A} f(H)$, where $f$
runs over $A$-linear forms. The exact value of this ideal will
determine the obstruction.

\begin{proposition}\label{prop:trace}
With the data above,
\[
 H=JH,\qquad \tr(H)=J,\qquad
 H\dbt_A M \xrightarrow{\ \mathrm{mult}\ } XJ
 \text{ is an isomorphism}.
\]
Moreover
\[
 \Tor_3^A(A/(X,Y),A/(X,Z))\simeq A/J .
\]
\end{proposition}
\begin{proof}
Since $YH=(X)\cap(Y)$, $H$ is not finitely generated. Its reduction
$E=H/\pi H$ is an ideal in $V$ by saturation. It has no element of
minimum value, since otherwise the same lifting argument would make
$H$ principal. Thus $E=\m E$. By the map $b\mapsto(-Yb/X,b)$,
$H$ identifies with the kernel of the row $(X,Y)$, so it satisfies
the module hypotheses of Section~\ref{s:upper}.
Lemma~\ref{lem:multiples} gives $H=JH$, hence $\tr(H)\subseteq J$.
The factorization of $j\id_H$ in Theorem~\ref{thm:factor} gives
the reverse inclusion. Indeed every form on $H$ is multiplication
by a fraction, as is seen after tensoring with $\Frac A$. Writing
$j\id_H$ as a sum of two rank-one maps $h\mapsto h_i f_i(h)$
therefore gives $j=\sum_i f_i(h_i)$.

Inside $\Frac A$ we have $\Hom_A(H,A)=X^{-1}M$. To see this, write
a multiplier as $b/X$ using $X\in H$. Then $Z\in H$ forces
$b\in(X:Z)=M$, and the converse follows from $HM\subseteq XA$.
Thus $HM=X\tr(H)=XJ$. As for $H$, the row $(X,Z)$ has kernel
$M$ via $b\mapsto(-Zb/X,b)$. Tensoring this inclusion with $H$
remains injective because
$\Tor^A_1(H,(X,Z))=\Tor^A_2(H,A/(X,Z))=0$
by Theorem~\ref{thm:syzygy}. On this tensor product the first
coordinate is $-Z/X$ times the second in the fraction field, so
the second coordinate, multiplication, is injective. Higher Tor
vanishes by the same sequence and dimension shifting.

Shift twice along the presentation of $A/(X,Y)$ to obtain
$\Tor_1^A(H,A/(X,Z))$. It is computed as the homology at $H\oplus H$ of
\[
 H\otimes_A M\longrightarrow H\oplus H
       \xrightarrow{\ (X,Z)\ } H .
\]
Indeed a free module surjecting onto $M$ gives the same boundaries,
since tensoring preserves surjections. A cycle $(r,b)$ has $b\in H\cap(X:Z)=XA$. Conversely each $Xa$
gives the unique cycle $(-Za,Xa)$, since $Z\in H$. The second
coordinates of the boundaries form exactly $HM=XJ$. Hence the
homology is $XA/XJ\simeq Q$.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{thm:main}]
Proposition~\ref{prop:good} handles \eqref{S}. Otherwise
Lemma~\ref{lem:colon} rules out coherence and the GCD property in
both rings. Corollary~\ref{cor:upper} gives the upper bounds and
the annihilation statement, also after localization. The cyclic
pair in Proposition~\ref{prop:trace} attains the bound precisely
on $V(J)$, since $Q$ survives at every prime containing $J$.
All modules over a localization are localizations of $A$-modules,
so off $V(J)$ every third Tor vanishes. Finally $Q[1/\pi]$ is its
fraction field, and $Q$ has precisely two primes.
\end{proof}

\section{Higher rank and the Witt criterion}\label{s:high}

\begin{proposition}\label{prop:high}
Suppose $0<w(b)<\infty$ and $D=\bigcap_{n\ge1}b^n A\ne0$.
There is a pair $X,g$ with nonzero reductions such that
$(X:g)=D$. Their principal ideals have intersection not countably
generated in either $A$ or $B$.
\end{proposition}
\begin{proof}
The ideal $D$ is closed and $\pi$-saturated. Choose $X\in D$ with
nonzero reduction by removing a power of $\pi$. Put
\[
 X_j=X/b^j,\qquad g=\sum_{i\ge0}\pi^{i^2} X_{i^2}.
\]
If $z\in D$, summing the series with coefficients $z/b^{i^2}$
shows $zg\in XA$. Conversely let $zg\in XA$. Truncate modulo
$\pi^{(i+1)^2}$ for any $i\ge1$. The terms of index less than $i$,
as well as $XA$, lie in $X_{i^2} b^{2i-1} A$. It follows that
\[
 \pi^{i^2}X_{i^2}z\in X_{i^2} b^{2i-1}A+\pi^{(i+1)^2}A .
\]
First cancel $X_{i^2}$ by preservation of $\pi$-adic order, then
cancel $\pi^{i^2}$ using saturation of $b^{2i-1}A$. This gives
$z\in b^{2i-1}A+\pi^{2i+1}A$. Fixing any exponent of $b$ and
letting $i$ grow proves $z\in D$ by closedness. Since $D=bD\ne0$,
Nakayama's lemma prohibits finite generation. Now
$(X)\cap(g)=gD$ and Proposition~\ref{prop:den} applies.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:witt}]
The rank-one case follows from Theorem~\ref{thm:main} and its proof.
In higher rank there exist $a_0,b_0\in V$ with
$v(a_0)>n v(b_0)>0$ for every $n\ge1$, by the ordered group
criterion for the Archimedean property. For $b=[b_0]$ the nonzero
element $[a_0]$ belongs to all $b^n A$ by multiplicativity of
Teichm\"uller lifts. Proposition~\ref{prop:high} excludes both
coherence and the GCD property, integrally and after localization.
\end{proof}

\section{Divisors of the cyclotomic element}\label{s:cyclo}
Let $C$ be a perfectoid field of characteristic zero containing a
compatible system of primitive $p^n$-th roots of unity. Put
$F=C^\flat$, $V=\cO_F$, $A=W(V)$ and $\pi=p$. Write $v$ for the
valuation on $F$ induced by $v_C(p)=1$. With $\varphi$ denoting
Witt Frobenius, put
\[
 \epsilon=(1,\zeta_p,\zeta_{p^2},\ldots),\qquad u=\epsilon-1,\qquad
 \mu=[\epsilon]-1,\qquad
 \xi=\mu/\varphi^{-1}\mu,\qquad \xi_i=\varphi^{-i}\xi\quad(i\ge0).
\]
The fraction for $\xi$ is a geometric sum. Here $J=W(\m)$.
Theorem~\ref{thm:deep} writes $\mu$ as a sum of two products in
$J$. Following the question in \cite[p.~329]{BMS}, we ask
when one product suffices. In this section
$\N=\{0,1,2,\ldots\}$ and $E$ is called eventually periodic if its
indicator is periodic outside a finite initial interval.

\begin{theorem}\label{thm:cyclo}
For divisors of $\mu$ up to units the map
\[
                    X\longmapsto E_X=\{i\in\N:\xi_i\mid X\}
\]
is an order embedding for divisibility and inclusion. Complement
corresponds to $X\mapsto\mu/X$. A divisor lies in $J$ exactly when
its support $E_X$ is infinite. The image has the following descriptions.
\begin{enumerate}
\item If $F$ is spherically complete, the image consists of the
      sets $E$ with $\sum_{i\in E}p^{-i}\in v(F^\times)$.
\item For algebraically closed $F$ the image contains all eventually
      periodic sets. If also $v(F^\times)\subseteq\Q$, these are all
      the supports. In particular this holds for $C=\C_p$.
\item For every finite extension $C$ of
      $C_0=\widehat{\Q_p(\mu_{p^\infty})}$ the image consists
      exactly of the finite and the cofinite sets.
\end{enumerate}
Thus the least number of products in $J$ summing to $\mu$ is one
over $\C_p$ and two over every such finite extension of $C_0$.
\end{theorem}

To our knowledge, the support criteria in parts~(1) and~(3) are
new. Part~(3) excludes a factorization of $\mu$ into two elements
of $J$ over every finite extension of $C_0$. As the example in
\emph{Further questions} shows, the obstruction can persist when
the weight of the proposed support belongs to the value group.

\subsection*{The order embedding}
The tilt formula gives $v(u)=p/(p-1)$ by taking the limit of
$p^n v_C(\zeta_{p^n}-1)$. Thus $v(\bar\xi_i)=p^{-i}$.
By \cite[Example 3.16]{BMS}, $\xi$ generates the kernel of
$\theta:A\to\cO_C$, so the $\xi_i$ are prime and pairwise
nonassociate. Each maps to $p$ in $W(k)$. We have
\[
             \mu=\left(\prod_{i<n}\xi_i\right)\varphi^{-n}\mu .
\]
For $XY=\mu$ both reductions are nonzero. Every $\xi_i$ divides at
least one factor. Every finite product of distinct assigned primes
divides that factor. In particular,
\[
 v(\bar X)\ge \sum_{i\in E_X}p^{-i},\qquad
 v(\bar Y)\ge \sum_{i\in E_Y}p^{-i}.
\]
Adding shows that the inequalities are equalities and that the sets
partition $\N$. Counting one extra copy also rules out a repeated
prime. A finite support forces association to that finite product
since the remaining factor has unit residue. An infinite support
forces divisibility of the image in $W(k)$ by every power of $p$.
These observations prove the assertion about $J$.

For clarity, if $P_n=\prod_{i\in E,\ i<n}\xi_i$ divides $X$ and $Y$
for all $n$ and $v(\bar X)=\sum_{i\in E}p^{-i}<\infty$, then $X\mid Y$.
Indeed $z=Y/X\in W(F)$ exists there since $X$ is a unit in that ring.
The elements $D_n=X/P_n$ satisfy $D_n z\in A$ and
$v(\bar D_n)\to0$. Hence $\bar z\in V$. Replace $z$ by
$(z-[\bar z])/p$. The same conditions persist since
$pW(F)\cap A=pA$. Repetition puts all digits of $z$ in $V$, proving
the claim. Apply it with $E=E_X\subseteq E_Y$ to obtain the order
embedding. Apply Remark~\ref{rem:end} to the prescribed primes,
inserting $1$ at omitted indices, to construct such an $X$ in
case (1). Taking $Y=\mu$ proves $X\mid\mu$, and the value equality
excludes additional primes. This also proves necessity in (1).

\subsection*{Algebraically closed fields}
Ansch\"utz~\cite[Lemma 4.6 and the proof of Theorem 4.9]{Ans}
gives the underlying Frobenius equation and compares the product
of the resulting factors with $\mu$ up to a scalar. For unramified
coefficients of degree $d$, Frobenius permutes the $d$ components
cyclically. This is the source of the periodic factorization below,
including the even and odd factors for $d=2$. We give a direct
lifting argument to identify the support of each factor. It uses
no filtered exactness assertion from \cite{Ans}.

Fix $d\ge1$. Solve $X=\xi\varphi^{-d}X$, or equivalently
$\varphi^d X=\varphi^d(\xi)X$, with nonzero reduction. Start with a
nonzero root of $x^{p^d-1}=\bar\xi^{p^d}$ in $F$. It is integral.
Given a solution modulo $p^l$, adding $p^l[y]$ reduces the next
correction to an equation
$y^{p^d}-\bar\xi^{p^d} y=c$ with $c\in V$.
A root exists in $F$ and is integral by the monic equation.
Completeness gives $X$. Now $Y=\prod_{j<d}\varphi^{-j}X$ satisfies
$Y=\xi\varphi^{-1}Y$, as does $\mu$. Their quotient in $W(F)^\times$
is Frobenius fixed, hence lies in $\Z_p^\times$ by inspection of
digits. Iteration of the equation for $X$ shows $d\N\subseteq E_X$.
The $d$ shifted supports already cover every index, so each is
exactly its prescribed residue class. Products realize their unions.
For an eventually periodic set, choose an initial segment of length
$n$, multiply its prescribed primes, and append a $\varphi^{-n}$
shift of the periodic construction. The displayed factorization of
$\mu$ proves divisibility. Conversely a rational value of
$v(\bar X)/p$ has an eventually periodic base-$p$ expansion.
The digits here are $\mathbf 1_{E_X}(i)$, starting at place $i+1$.
The two possible expansions at a terminating value are both
eventually periodic, including the endpoint $1$ when $p=2$.
This proves (2).

\subsection*{Finite extensions of the cyclotomic tower}
Here an obstruction to splitting a divisor is visible in the negative
exponents of a logarithm. A norm permits us to do the calculation in
the base field even if the degree is divisible by $p$.

The finite cyclotomic layers are totally ramified and generated
integrally by $\zeta_{p^n}-1$ by Eisenstein. Frobenius on the
integers modulo $p$ is surjective by passing to the next layer.
Completion preserves this quotient. Thus $C_0$ is perfectoid.
Its tilt $F_0$ is the completion of
\[
                    \bigcup_{r\ge0}\F_p((u^{1/p^r})).
\]
Indeed these series fields embed by evaluation. The projection
$\cO_{F_0}\to\cO_{C_0}/p$ is onto, with kernel the elements of
valuation at least one. The elements $\epsilon^{1/p^r}$ project to
$\zeta_{p^r}$ modulo $p$. After subtracting a polynomial approximation,
divide the difference by $u^{(p-1)/p}$ of valuation one and iterate.
This proves density on the integers, hence on the field.
By \cite[Theorem 3.7]{Sch}, $F/F_0$ is finite. Write
$h=[F:F_0]$ and $a=v_p(h)$. For this calculation put
$\nu=(p-1)v/p$, so $\nu(u)=1$ and
$\nu(F_0^\times)=\Z[1/p]$.

Set $R=W(F_0)$, $R^+=W(\cO_{F_0})$, and $t^\beta=[u^\beta]$ for
$\beta\in\Z[1/p]$. For $m\ge1$ we have an additive decomposition
\begin{equation}\label{eq:negative}
 R/(R^++p^m R)=
   \bigoplus_{\substack{\beta\in\Z[1/p]\\\beta<0}}
                         (\Z/p^m\Z)t^\beta .
\end{equation}
For $m=1$, approximate modulo the valuation ring by an element of a
single Laurent series field. Its negative part is finite, and a
nonzero such polynomial has negative valuation. Next lift the finite
negative part and the integral residue separately and divide the
remaining difference by $p$. This gives existence by induction.
Reduce a relation modulo $p$, then use $pR\cap R^+=pR^+$ and divide
by $p$ to get uniqueness. Denote the resulting additive coefficients
by $c_{\beta,m}$. Frobenius multiplies exponents by $p$ and fixes
scalars. If $t^b Z\in R^++p^mR$ with $b\in\Z[1/p]$ nonnegative,
then $c_{\beta,m}(Z)=0$ for $\beta<-b$. Indeed multiplication by
$t^b$ respects the additive quotient for this sign of $b$.

For a unit $Z\in R^\times$ define
\[
                 \mathcal L(Z)=p^{-1}\log(Z/[\bar Z]) .
\]
This belongs to $R$, is additive on products and commutes with
Frobenius. The argument of the logarithm belongs to $1+pR$.
The valuation bound $k-1-v_p(k)\ge0$ tends to infinity, so the
formal logarithm identity for commuting variables can be evaluated
by total degree also at $p=2$. For $Z=[z]+pH\in R^+$ with $z\ne0$
and $H\in R^+$,
\[
 \mathcal L(Z)=\sum_{k\ge1}
            (-1)^{k+1}\frac{p^{k-1}}{k}[z]^{-k}H^k .
\]
Let $K_m=\max\{k\ge1:k-1-v_p(k)<m\}$. Every surviving term
modulo $p^m$ becomes integral on multiplication by
$t^{K_m\nu(z)}$. Thus for each fixed $\beta<0$ and $m$,
\begin{equation}\label{eq:tail}
 c_{\beta,m}(\mathcal L(Z))=0
                  \quad\text{if } K_m\nu(z)<-\beta .
\end{equation}

Take $X\mid\mu$, $E=E_X$, $e_i=\mathbf 1_E(i)$ and $P_n$ as above.
Form $N(X)$ by multiplying over the $h$ embeddings of $F/F_0$ in
a finite normal closure, acting on Witt coordinates. The extension
is separable since $F_0$ is perfect. Invariance on coordinates and
uniqueness of the extension of the valuation show that
\[
 N(X)=P_n^h R_n,\qquad R_n=N(X/P_n)\in R^+,\qquad
 \nu(\bar R_n)=h\,\frac{p-1}{p}\sum_{\substack{i\in E\\i\ge n}}p^{-i}
                         \longrightarrow0 .
\]
As $\mathcal L(\xi_j)=(\varphi^{-j}-\varphi^{-j-1})\mathcal L(\mu)$,
equation~\eqref{eq:tail} implies
\begin{equation}\label{eq:norm}
 c_{\beta,m}(\mathcal L(N(X)))=
 h\sum_{j<n}e_j c_{\beta,m}
       \big((\varphi^{-j}-\varphi^{-j-1})\mathcal L(\mu)\big)
\end{equation}
for fixed $\beta,m$ and all sufficiently large $n$ depending on them.
For fixed $m$ the left side has finite support in $\beta$.

If $p$ is odd, take $m=a+1$. Because of the multiplier $h$ it suffices
to compute $\mathcal L(\mu)$ modulo $p$ on the right. Raising the
congruence $[1+u^{1/p}]\equiv1+t^{1/p}\bmod p$ to the $p$-th power
gives $[1+u]\equiv(1+t^{1/p})^p\bmod p^2R$. Consequently
\[
       \mathcal L(\mu)\equiv
          \sum_{r=1}^{p-1}\frac{\binom p r}{p}t^{-r/p}
                                      \pmod {pR}.
\]
These exponents lie in distinct orbits under multiplication by $p$.
At $\beta_i=-(p-1)/p^{i+1}$, $i\ge1$, the right side of
\eqref{eq:norm} for sufficiently large $n>i$ is
$h(e_i-e_{i-1})$ modulo $p^{a+1}$. It vanishes for all large $i$.
Since $|e_i-e_{i-1}|\le1$, the digits stabilize.

For $p=2$ take $m=a+2$. Squaring twice gives
$[1+u]\equiv(1+t^{1/4})^4\bmod 8R$. Write $\mu/t=1+2d$. Then
\[
         d\equiv 2t^{-3/4}+3t^{-1/2}+2t^{-1/4}\pmod{4R}.
\]
Only $k=1,2,4$ survive in the divided logarithm, giving
\begin{align*}
 \mathcal L(\mu)&\equiv d-d^2-2d^4\\
   &\equiv 2t^{-3/4}+3t^{-1/2}+2t^{-1/4}-t^{-1}-2t^{-2}
                                              \pmod{4R}.
\end{align*}
The orbit of $-3/4$ occurs just once. At
$\beta_i=-3/2^{i+2}$, $i\ge1$, formula~\eqref{eq:norm} now gives
$2h(e_i-e_{i-1})$ modulo $2^{a+2}$. Again the digits stabilize.
The extra digit detects a difference that the reduction modulo two
alone would miss.

In both cases $E$ is finite or cofinite. Conversely every finite
support is realized by a finite product and the complementary
divisor gives its complement. This proves (3). Finally a single
product in $J$ requires two infinite complementary supports.
The even and odd indices work in (2), and no such partition occurs
in (3). This completes the proof of Theorem~\ref{thm:cyclo}.

\section*{Further questions}
Two limitations lead to concrete questions. First, in higher rank
Proposition~\ref{prop:high} detects failure of coherence, but its
ideal $D$ need not have the trace computed in
Proposition~\ref{prop:trace}. Is the weak dimension of $W(V)$
bounded independently of the rank? Second, for general perfectoid
$C$, which subsets of $\N$ satisfy the simultaneous divisibility
conditions defining a divisor of $\mu$? The finite extension case
shows that the value of the first digit alone can be insufficient.
For example take $C=C_0(p^{1/(p^2-1)})$. The weight
$\sum_{i\ge0}p^{-2i}=p^2/(p^2-1)$ belongs to its value group,
which equals that of the tilt. Nevertheless
Theorem~\ref{thm:cyclo}(3) excludes the even indices as a support.

\appendix
\section{Scope of the formal verification}\label{s:lean}
Selected results have been formally verified in Lean 4.36.0 with
Mathlib. A fresh build checked the 135 supplied proof modules, their
aggregate import and theorem audit, and three additional files. Of the 487 distinct declarations
audited for axioms, none used axioms outside propositional extensionality,
classical choice and quotient soundness. The accompanying archive includes the sources, pinned versions,
build commands, full compilation logs, and the statements of the
audited principal theorems.

The formal results include bijectivity of ordinary ideal multiplication,
the discrete valuation quotient and its completeness, the flatness
criterion and positive self-Tor vanishing for the ideal and the quotient.
They also include the coherence localization criterion, the Witt
classification with its valuation hypotheses, and a Teichm\"uller
factorization under algebraic closure. The supplementary correspondence
table specifies which valuation and comparison arguments are used
on paper.

The additional file \texttt{Extension.lean} checks the rectangular
map identities underlying \eqref{eq:mat} and \eqref{eq:reflect}, the
gain in precision, the elimination recurrence and the two-digit
identity. It also checks the cycle and boundary descriptions in
Proposition~\ref{prop:trace}. Assuming the indicated ideal
relations, \texttt{Homology.lean} constructs a linear equivalence
between $A/J$ and the cycles modulo the boundaries.
The construction of those ideals, the proof of the trace equality,
the homological upper bound, the exact third Tor theorem and the
classification of cyclotomic supports are paper proofs. Formal
verification of the entire manuscript is not claimed.

\subsection*{Disclosure and availability}
This manuscript was generated with assistance from OpenAI's ChatGPT
and Codex, including mathematical exploration, proof development,
drafting, computational checks and Lean code. Additional AI reviews
were used to look for errors. The work has not been peer reviewed.
The accompanying materials include the AI use statement and
reproduction instructions. No empirical dataset was used.


\clearpage
\begin{thebibliography}{15}

\bibitem{Ans}
J. Ansch\"utz,
\emph{Breuil--Kisin--Fargues modules with complex multiplication},
\href{https://arxiv.org/abs/1707.08857v1}{arXiv:1707.08857v1} (2017).
See also the \href{https://doi.org/10.1017/S1474748024000434}{published erratum}.

\bibitem{AJW}
M. A. Aouichaoui, A. Jones and Y. Wang,
\emph{Coherence and the Hilbert--syzygy identity for power series
over valuation domains},
\href{https://arxiv.org/abs/2611.05246v2}{arXiv:2611.05246v2} (2026).
Historical version, \href{https://arxiv.org/abs/2611.05246v3}{withdrawn in v3}.

\bibitem{BMS}
B. Bhatt, M. Morrow and P. Scholze,
\emph{Integral $p$-adic Hodge theory},
\href{https://doi.org/10.1007/s10240-019-00102-z}{Publ. Math. IHES
\textbf{128} (2018), 219--397}.

\bibitem{GR}
O. Gabber and L. Ramero,
\emph{Almost ring theory}, sixth release,
\href{https://arxiv.org/abs/math/0201175v3}{arXiv:math/0201175v3} (2002).

\bibitem{HS}
F. Hebestreit and P. Scholze,
\emph{A note on higher almost ring theory},
\href{https://arxiv.org/abs/2409.01940v2}{arXiv:2409.01940v2} (2025).

\bibitem{Henkel}
T. Henkel,
\emph{An open mapping theorem for rings which have a zero sequence of units},
\href{https://arxiv.org/abs/1407.5647v2}{arXiv:1407.5647v2} (2014).

\bibitem{Jones}
A. Jones, \emph{Weak dimension of power series rings over valuation rings},
\href{https://doi.org/10.1016/j.jpaa.2024.107778}{J. Pure Appl. Algebra
\textbf{229} (2025), 107778}.

\bibitem{JS}
S. J{\o}ndrup and L. W. Small,
\emph{Power series over coherent rings},
\href{https://doi.org/10.7146/math.scand.a-11530}{Math. Scand.
\textbf{35} (1974), 21--24}.

\bibitem{Ked}
K. S. Kedlaya, \emph{Some ring-theoretic properties of $\Ainf$},
\href{https://arxiv.org/abs/1602.09016v5}{arXiv:1602.09016v5} (2019).

\bibitem{Li}
Y. Li, \emph{Inner rank and weak global dimension of free power series
rings over principal ideal and valuation domains},
\href{https://doi.org/10.5281/zenodo.25879069}{Zenodo,
doi:10.5281/zenodo.25879069} (2027).
Also \href{https://hexagonmath.org/abs/2701.00966v1}{Hexagon
2701.00966v1}, \href{https://hexagonmath.org/pdf/2701.00966v1\#page=16}{Theorem D, p.~16}.

\bibitem{Morrow}
M. Morrow, \emph{Notes on the $\Ainf$-cohomology of integral $p$-adic
Hodge theory},
\href{https://arxiv.org/abs/1608.00922v1}{arXiv:1608.00922v1} (2016).

\bibitem{Pridham}
J. P. Pridham, \emph{On $q$-de Rham cohomology via $\Lambda$-rings},
\href{https://doi.org/10.1007/s00208-019-01806-7}{Math. Ann.
\textbf{375} (2019), 425--452}.
See also \href{https://arxiv.org/abs/1608.07142v4}{arXiv:1608.07142v4}.

\bibitem{Sch}
P. Scholze, \emph{Perfectoid spaces},
\href{https://www.math.uni-bonn.de/people/scholze/PerfectoidSpaces.pdf}{Publ.
Math. IHES \textbf{116} (2012), 83--161}.

\bibitem{Wang}
Y. Wang, \emph{Spherical completeness, coherence, and GCD properties of
formal power series and Witt vector rings},
\href{https://arxiv.org/abs/2608.04897v2}{arXiv:2608.04897v2} (2026).

\bibitem{Zelich}
I. Zelich, \emph{Almost Witt vectors},
\href{https://arxiv.org/abs/2205.14745v2}{arXiv:2205.14745v2} (2023).

\end{thebibliography}
\end{document}